%% file: c145_manuscript.tex
\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{balance}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}

\hypersetup{pdftitle={Graph identification from first- and second-order response in single-port reaction-diffusion systems},pdfauthor={Mark Gladden},pdfsubject={C145 / D50D-MX004-02}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\spanop}{span}

\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\K}{\mathcal K}
\newcommand{\M}{\mathcal M}
\newcommand{\Frob}{\mathrm F}

\title{Graph identification from first- and second-order response\\in single-port reaction--diffusion systems}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{8 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Can the first nonlinear correction identify a diffusion graph that linear response does not distinguish? We study connected, symmetric, nonnegative-weight graphs with known positive uniform decay and coordinatewise quadratic reaction. One unknown normalized real profile provides both actuation and observation. Exact first and mixed-second terminal-response derivatives, in all temporal input directions on any one positive horizon, identify the graph and signed profile in explicit sufficient regimes. Competitors may have initially unknown size and topology; both models are cyclic. For arbitrary finite size, spectral-band and vertex-separation conditions force identification up to one simultaneous vertex permutation. Joint signatures extend this criterion to some repeated-valued profiles. Independently of these conditions, every source with at most five vertices is identified; a rooted extension reaches six vertices. The proof characterizes the symmetric-tensor response nullspace and shows that it cannot contain a nonzero difference of physical multiplication tensors in the stated regimes. Exact examples exhibit both linear-response ambiguity and identification despite a large tensor nullspace. A finite positive grid also gives a global tensor-error estimate under exact spectral and signed-unit calibration. The results concern uniqueness and conditional stability; recovery from noisy, finitely sampled temporal data remains a separate problem.
\end{abstract}
\vspace{0.7em}]

\section{Introduction}\label{sec:intro}
A scalar experiment can reveal the decay rates of a network without revealing how its modes are distributed over vertices. A known local nonlinearity couples those modes. The question here is whether its first correction to linear response determines the underlying graph, rather than merely improving a fitted input--output model.

We answer this question for symmetric diffusion with coordinatewise squaring and one collocated spatial profile. The data are the first and mixed-second derivatives of the zero-state response in \emph{all} temporal input directions on one fixed positive horizon. The graph, signed profile, and competing model size are unknown; both models must be cyclic.

The main result is a global uniqueness theorem in arbitrary finite dimension under an explicit sufficient condition on the source. The decisive object is the difference of two physical multiplication tensors: each tensor records pointwise multiplication in an unknown orthonormal vertex frame. Second response determines only a projection of this tensor. We characterize its entire linear nullspace, then compare two estimates on an equal-data difference. The response constraint makes certain tensor slices small; the physical algebra makes those same slices control the whole difference. A strict contraction forces equality globally, without linearizing the physical constraints.

A trace identity gives identification through five vertices without a band or profile-separation condition, and a rooted extension reaches six vertices. In arbitrary size, the three cancelled spectral moments lead to joint signatures built from $(b,Lb,L^2b)$, allowing repeated port values. Section~\ref{sec:examples} illustrates the distinct mechanisms: a four-vertex pair has identical first responses but different second responses, while a thirteen-vertex example is identified despite 165 tensor null directions. Separately, under exact calibration, finitely many positive transfer samples control the remaining tensor error.

\paragraph{Relation to earlier work.}
Higher-order linearization in semilinear inverse problems extracts products of solutions of the linearized equation; for a quadratic nonlinearity the second derivative yields triple-product identities~\cite[Proposition~2.2]{lassas}. Single-point output can also suffice in an elliptic coefficient problem when spatial boundary inputs vary~\cite[Theorem~1.1]{salotzou}. Here all input variation is temporal at one fixed unknown collocated profile. The resulting projection of the multiplication tensor is therefore the object to invert.

Karachalios, Gosea, Gkimisis, and Antoulas distinguish linear calibration, second-kernel ambiguity, and higher-kernel constraints for general quadratic systems~\cite[arXiv v2, Sections~2.5.2--2.5.3 and Remarks~2.1, 2.3]{karachalios}. Their unresolved general finite-order question motivates the restrictions used here: a prescribed vertexwise reaction, symmetry, and collocation. The general quadratic model imposes symmetry between the two input indices, but not full three-index symmetry; vertexwise multiplication in an orthonormal frame here gives full three-index symmetry, with collocation supplying the common overlap weights. After ground calibration we work in the smaller fully symmetric ground-zero space; their rank-deficiency discussion does not give its nullity formula. Bartosiewicz's polynomial realization theorem, restated by \mbox{N\v{e}mcov\'a}~\cite[Theorem~4.2]{nemcova}, concerns full-response realizations up to polynomial isomorphism.

For graph diffusion, Bl\aa sten, Isozaki, Lassas, and Lu recover graphs from heat source-to-solution data on an observed vertex subset under geometric hypotheses~\cite[Theorems~1.3 and~1.8]{blastenheat}. Their spatial data differ from the fixed unknown rank-one profile here. Semilinear wave inversion on metric trees uses boundary data in an edgewise PDE model~\cite{avdonin}. Vanelli and Hendrickx obtain generic \emph{local} identifiability for known directed topology and analytic node nonlinearities~\cite[Theorem~1, version~4]{vanelli}; our conclusion is global in the stated source classes and for a prescribed quadratic reaction.

The algebraic endpoint is established. Boralevi, Draisma, Horobe\c{t}, and Robeva relate orthogonal tensor decomposition to associative metric algebras~\cite[Section~3.1]{boralevi}; Schildkraut and Speciel reconstruct weighted graphs from the full spectrum and eigenfunction triple products~\cite[Theorem~1.8 and Appendix~A]{schildkraut}. The step addressed here is to force that multiplication table from its rank-one temporal-response projection. We do so by comparing the complete response kernel with global constraints on tensors of the vertex model. Other projected Volterra-tensor and orthogonal-tensor recovery problems use different observation operators~\cite{usevich,mickelin}.

Section~\ref{sec:model} states the identification regimes and proof route. Sections~\ref{sec:calibration}--\ref{sec:kernel} calibrate the data and resolve the small-source cases; Sections~\ref{sec:physical}--\ref{sec:joint} prove the arbitrary-size criteria. Section~\ref{sec:stability} treats conditional stability, and Section~\ref{sec:examples} gives physical examples. Verification scope is kept separate in Section~\ref{sec:verification}.

\section{Model and identification}\label{sec:model}
Let $V$ contain $N\geq1$ vertices. For symmetric weights $w_{vw}=w_{wv}\geq0$ with $w_{vv}=0$, write
\begin{equation}\label{eq:laplacian}
 (Lx)_v=\sum_{w\ne v}w_{vw}(x_v-x_w),\qquad B=\mu I+L.
\end{equation}
The positive-weight support is connected, $\mu>0$ is known, and the inner product is $\ip xy=\sum_{v\in V}x_vy_v$ (counting measure). The experiment is
\begin{equation}\label{eq:model}
 \dot x=-Bx+x\odot x+bf(t),\quad x(0)=0,\quad y(t)=b^{\mathrm T}x(t).
\end{equation}
The coefficient of the coordinatewise square is known and equal to one. The unknown real profile $b$ satisfies $\norm b_2=1$ and is \emph{cyclic}:
\begin{equation}\label{eq:cyclic}
 \spanop\{b,Bb,\ldots,B^{N-1}b\}=\R^N.
\end{equation}
Neither the entries nor the mean of $b$ need be positive. A single port means one fixed spatial profile with a variable scalar temporal input; it need not be supported at one vertex. Thus \emph{single-port} is a rank-one actuation/observation condition, while \emph{rooted} will mean $b=\pm e_r$. We call models satisfying these assumptions \emph{admissible}.

Fix any $\tau>0$. We use the actual zero-state response on a sufficiently small ball about zero in $C([0,\tau])$, with the supremum norm, and its local $C^2$ dependence on the input. The original formal endpoints expose these as premises. The later paper-facing Lean interfaces construct an actual local $C^2$ response and identify its measured jets with those of any actual locally $C^2$ response of the same graph; compact applications of Theorems~\ref{thm:main} and~\ref{thm:joint} incorporate this construction. Appendix~\ref{app:localresponse} retains the classical variation-of-constants justification. No global-in-amplitude solution is required. With $Y_\tau(f)=y_f(\tau)$, the data are
\begin{equation}\label{eq:jets}
 J_1[f]=DY_\tau(0)[f],\qquad
 J_2[f,g]=\tfrac12D^2Y_\tau(0)[f,g]
\end{equation}
for every $f,g\in C_c^\infty((0,\tau))$. The factor $1/2$ fixes our symmetric second-kernel convention. These are all temporal directions of two derivative orders, not two experiments or finitely many time samples. No nonzero initial preparation is available.

Identification means that every admissible competitor with the same data and the same known $\mu$ has the same size and satisfies
\begin{equation}\label{eq:permutation}
 L'=PLP^{\mathrm T},\qquad b'=Pb
\end{equation}
for one permutation matrix $P$. A competitor is not assigned the source topology or size in advance. The conclusion identifies $L$, $-B$, and $b$; arbitrary diagonal self-loop weights, if introduced in a weight-matrix convention, cancel from $L$ and are not identifiable.

\subsection{Main theorem: a sufficient arbitrary-size regime}
Symmetry and cyclicity give simple full decay rates
\begin{equation}\label{eq:rates}
 \begin{gathered}
 \lambda_0=\mu<\lambda_1<\cdots<\lambda_n,\qquad n=N-1,\\
 a_i=\ip b{\phi_i}>0.
 \end{gathered}
\end{equation}
in an orthonormal eigenbasis, oriented by the nonzero overlaps. Thus $\lambda_i$ already includes $\mu$. For $N\geq3$, set
\begin{equation}\label{eq:banddefs}
 \ell=\lambda_1,\quad u=\lambda_n,\quad \Delta=u-\ell,\quad
 b_\perp=b-\frac{\one^{\mathrm T}b}{N}\one,
\end{equation}
so $\Delta>0$, and let $\delta_b=\min_{v\ne z}|b_v-b_z|$.

\begin{theorem}[A separated-port spectral-band criterion]\label{thm:main}
Suppose an admissible source has $N\geq3$, $\delta_b>0$, $u<2\ell$, and
\begin{equation}\label{eq:qcheb}
 q_{\rm Ch}:=\frac{\sqrt{N+2}\,\norm{b_\perp}_2}{32\delta_b}
 \left(\frac{u-\ell}{2\ell-u}\right)^3<1.
\end{equation}
Then every admissible competitor of initially unrestricted finite size and topology, with the same known $\mu$ and the same data \eqref{eq:jets}, has the same size and satisfies \eqref{eq:permutation} for one simultaneous vertex permutation.
\end{theorem}
Only the source is required to satisfy the displayed band, separation, and contraction conditions. The competitor is any admissible model. This is an explicit sufficient regime, not a necessary condition and not an unrestricted all-size theorem. When the vertex profile is unknown, $\delta_b$ is a source-class assumption, not automatically a separately observable certificate. The width $\Delta$ measures the whole non-ground band, not the smallest gap between adjacent eigenvalues. Section~\ref{sec:contraction} gives a sharper spectral projection criterion; Section~\ref{sec:joint} replaces distinct entries of $b$ by joint separation through $(b,Lb,L^2b)$.

\begin{corollary}[Sufficiently large known decay]\label{cor:decay}
For $N\geq3$, fix a connected symmetric $L$ and a normalized cyclic $b$ with distinct entries. Let $D\geq\norm L_2$, $D>0$. Any known $\mu>D$ satisfying
\begin{equation}\label{eq:largedecay}
 \frac{\sqrt{N+2}\norm{b_\perp}_2}{32\delta_b}
 \left(\frac{D}{\mu-D}\right)^3<1
\end{equation}
puts the source in the identifiable regime. In particular, this holds for all sufficiently large $\mu$.
\end{corollary}
For $N\leq2$ Theorem~\ref{thm:small} already applies. For larger $N$, the corollary follows from $\Delta\leq D$ and $2\ell-u\geq\mu-D$. Selecting a different known decay changes the experiment; it is not an inference about every fixed positive decay, nor an identification of unknown damping.

\subsection{Universal small-source results}
\begin{theorem}[Universal small-source identification]\label{thm:small}
Every admissible source with $N\leq5$ is identified by \eqref{eq:jets}, against every admissible competitor. No spectral-band or vertex-value separation condition is needed.
\end{theorem}
\begin{corollary}[A rooted six-vertex source]\label{cor:root}
An admissible source with $N\leq6$ and $b=\pm e_r$ is identified by the same data. The competitor need not be assumed rooted.
\end{corollary}
Theorem~\ref{thm:small} is proved in Section~\ref{sec:kernel}. For Corollary~\ref{cor:root}, the second kernel detects root support, so rootedness need not be imposed on the competitor; see Appendix~\ref{app:root}. Neither result requires the band condition in Theorem~\ref{thm:main}.

\begin{table*}[t]
\caption{Selective result map; Section~\ref{sec:verification} gives the full formal inventory. Identification uses all temporal directions in \eqref{eq:jets} on one fixed $\tau>0$; only the source is required to satisfy the additional conditions, and every competitor is admissible and cyclic. Stability instead fixes calibration on both models. Formal status records the supplied Lean evidence, with qualifications in Section~\ref{sec:verification}.}\label{tab:scope}
\centering\small
\begin{tabularx}{\textwidth}{@{}p{0.21\textwidth}p{0.39\textwidth}X@{}}
\toprule
Result & Additional conditions & Conclusion and formal scope\\
\midrule
Theorem~\ref{thm:main}: separated port & $N\geq3$, $\delta_b>0$, $u<2\ell$, $q_{\rm Ch}<1$ & Graph and signed-port identification; accepted original-graph endpoint\\[4pt]
Theorem~\ref{thm:small}: small sources & $N\leq5$; no band or entry separation & Same identification; accepted original-graph endpoint\\[4pt]
Corollary~\ref{cor:root}: rooted sources & $N\leq6$, $b=\pm e_r$ & Same identification; competitor rootedness follows; analytic proof\\[4pt]
Proposition~\ref{prop:sharp}: sharper port bound & Theorem~\ref{thm:main} with $q_*<1$ replacing $q_{\rm Ch}<1$ & Same identification; accepted contraction component, analytic endpoint\\[4pt]
Theorem~\ref{thm:joint}: joint signatures & $N\geq3$, $\theta>1$, $\delta_H>0$, literal $q_H<1$ & Same identification, including repeated-valued \mbox{ports}; accepted original-graph endpoint\\[4pt]
Lemma~\ref{lem:grid}: positive grid & Exact common calibration; $2N-1$ distinct positive nodes per axis & Grid kernel equals the full response kernel; accepted\\[4pt]
Theorem~\ref{thm:stability}: tensor stability & Exact spectral/overlap and signed-unit calibration; separating signatures and the kernel bound \eqref{eq:bundle}, with $q<1$ & Global tensor-error estimate with positive least measurement gain; accepted general conditional estimate\\
\bottomrule
\end{tabularx}
\end{table*}

\subsection{Proof route and coordinate conventions}
First, the responses determine the size, spectral rates, port overlaps, and a signed algebra unit (Section~\ref{sec:calibration}). The remaining unknown is the multiplication tensor $C$, whose entries describe pointwise products of eigenfunctions. Equality of second response puts $E=C'-C$ in a linear nullspace $\K$ (Section~\ref{sec:kernel}). A physical difference must also join two multiplication tables. Trace identities settle the small-source cases. In arbitrary size, separating slices control a physical difference from below (Section~\ref{sec:physical}), whereas membership in $\K$ controls the same slices from above (Section~\ref{sec:contraction}). Figure~\ref{fig:proofroute} displays how these constraints meet. Once $E=0$, the common multiplication algebra identifies the vertices.

We use two orthonormal coordinate frames. Modal coordinates diagonalize $B$ and expose the response nullspace. Source vertex coordinates diagonalize pointwise multiplication and expose physical constraints. The tensor $C$ and its difference $E$ denote the same multilinear objects in either frame; their Frobenius norms are unchanged by this orthogonal change of coordinates. Only the transfer formula uses the overlap-weighted tensor $T$. Vertex indices are $v,w,z$; modal indices are $i,j,k$, with $i=0$ denoting the ground mode. The band width is $\Delta=u-\ell$, whereas $w_{vz}$ denotes an edge weight. The scaled modal locations $t_i$ in Section~\ref{sec:contraction} are dimensionless, not observation times.

\begin{figure*}[t]
\centering
\input{figures/proof_route.tex}
\caption{The arbitrary-size identification mechanism. For source signatures $H=(h_r)$, write $\mathcal S_H(E)=(\sum_r\|E_{h_r}\|_{\Frob}^2)^{1/2}$. An equal-data competitor produces a difference satisfying \emph{both} constraints. The strict inequality $q=\sqrt{N+2}\,\beta/\delta_H<1$ forces $E=0$. One signature gives Theorem~\ref{thm:main}; the quadratic-Krylov bundle gives Theorem~\ref{thm:joint}. All norms are invariant under the displayed orthogonal change of frame. Small sources instead use the nullspace and trace argument of Section~\ref{sec:kernel}.}\label{fig:proofroute}
\end{figure*}

\section{Spectral calibration}\label{sec:calibration}
The following formulas specialize the quadratic Volterra representation~\cite[arXiv v2, Section~2.4.1]{karachalios} to the present graph model. The derivation specifies the information available from the two response derivatives, without higher response orders or nonzero initial preparations.

\subsection{Kernels on one positive horizon}
The first variation $v_f$ and the half-normalized mixed variation $z_{fg}$ solve
\begin{equation}\label{eq:variations}
 \dot v_f=-Bv_f+bf,\qquad
 \dot z_{fg}=-Bz_{fg}+v_f\odot v_g,
\end{equation}
with zero initial conditions. Variation of constants gives
\begin{align}
 K_1(r)&=b^{\mathrm T}e^{-Br}b,\label{eq:k1}\\
 K_2(r,t)&=\int_0^{\min(r,t)} b^{\mathrm T}e^{-Bz}
 \bigl(e^{-B(r-z)}b\odot e^{-B(t-z)}b\bigr)\,dz.\label{eq:k2}
\end{align}
In particular,
\begin{align*}
 J_1[f]&=\int_0^\tau K_1(\tau-s)f(s)\,ds,\\
 J_2[f,g]&=\int_0^\tau\!\!\int_0^\tau
 K_2(\tau-s,\tau-t)f(s)g(t)\,ds\,dt.
\end{align*}
Smooth-test separation determines $K_1$ on $(0,\tau)$ and the continuous kernel $K_2$ on $(0,\tau)^2$. The first kernel is real analytic. The second is jointly real analytic on each chamber $r>t>0$ and $t>r>0$, and continuous across the diagonal. Equality on the measured open subsets therefore extends to both connected chambers by the identity theorem. This is an exact uniqueness argument, not stable extrapolation of measured kernels.

Define the fully symmetric multiplication tensor in the orthonormal modal frame by
\begin{equation}\label{eq:cubic}
 C_{ijk}=\sum_{v\in V}\phi_i(v)\phi_j(v)\phi_k(v),\qquad
 T_{ijk}=a_i a_j a_k C_{ijk}.
\end{equation}
The weighted tensor $T$ is convenient for transfer functions; Frobenius norms and slice estimates below always concern $C$, not $T$. The Laplace transforms of $K_1$ and $K_2$ are
\begin{align}
 H_1(s)&=\sum_{i=0}^{n}\frac{a_i^2}{s+\lambda_i},\label{eq:h1}\\
 H_2(s,t)&=\sum_{i,j,k=0}^{n}
 \frac{a_i a_j a_k C_{ijk}}
 {(s+\lambda_i)(t+\lambda_j)(s+t+\lambda_k)}.\label{eq:h2}
\end{align}
Indeed, in the double transform of \eqref{eq:k2}, write the delays as $r=z+x$ and $u=z+y$, with $K_2(r,u)$ and integrate the three positive variables. All rates are positive, so these operations converge for positive real $s,t$. These variables are Laplace parameters, not temporal test functions or real harmonic frequencies. Additive spectral resonances require no exception.

\subsection{Size, overlaps, and the signed unit}
All residues of \eqref{eq:h1} are strictly positive. Equality of $H_1$ therefore identifies $N$, the ordered rates, and the $a_i^2$, including against an initially larger cyclic competitor. Orienting both modal frames by $a_i>0$ gives a common abstract spectral operator $\Lambda=\diag(\lambda_i)$ and port vector $a$. Writing $\Phi=[\phi_0\ \cdots\ \phi_n]$ and $\Phi'$ for the two orthogonal eigenvector matrices, this means
\[
 B=\Phi\Lambda\Phi^{\mathrm T},\quad b=\Phi a,
 \qquad B'=\Phi'\Lambda(\Phi')^{\mathrm T},\quad b'=\Phi'a.
\]
It does not yet identify the vertex bases $\Phi,\Phi'$.

Connectedness gives
\begin{equation}\label{eq:ground}
 \phi_0=\frac{\sigma}{\sqrt N}\one,\quad
 \sigma=\operatorname{sign}(\one^{\mathrm T}b),\quad
 C_{0jk}=\frac{\sigma}{\sqrt N}\delta_{jk}.
\end{equation}
Cyclicity makes the mean nonzero. Its sign is not determined by $H_1$: reversing $b$ leaves $H_1$ unchanged and reverses $H_2$. For any fixed $t>0$,
\begin{equation}\label{eq:sign}
 \Res_{s=-\mu}H_2(s,t)
 =\frac{\sigma a_0}{\sqrt N}
 \sum_{j=0}^n\frac{a_j^2}{(t+\lambda_j)(t+\lambda_j-\mu)}.
\end{equation}
The sum is positive, so its residue determines $\sigma$. At $s=-\mu$ the output denominators equal $t+\lambda_k-\mu>0$; even a rate $\lambda_k=2\mu$ causes no collision. Thus equal $H_1,H_2$ fix the entire ground slice and the common algebra unit. In modal coordinates that unit is $\sigma\sqrt N\,e_0$; in vertex coordinates it is $\one$. The calibrated difference $E=C'-C$ has zero entries whenever any index is zero.

\subsection{Why a complete table determines vertices}
The tensor represents ordinary multiplication of vertex functions:
\begin{equation}\label{eq:product}
 \phi_i\odot\phi_j=\sum_k C_{ijk}\phi_k.
\end{equation}
If the two calibrated tensors agree, their spectral identification is a unital algebra isomorphism between two copies of $\R^N$. Such an isomorphism permutes the primitive coordinate idempotents $e_v$: the nonzero idempotents that cannot be split into a sum of two nonzero orthogonal idempotents. These are precisely the indicator functions of individual vertices. More explicitly, the spectral identification $P=\Phi'\Phi^{\mathrm T}$ satisfies $PB=B'P$ and $Pb=b'$ before tensor equality is used. Equality of the multiplication tables says that $P$ also preserves pointwise products. The primitive-idempotent argument makes this same $P$ a permutation, giving \eqref{eq:permutation}. This is the established spectrum-plus-multiplication reconstruction endpoint~\cite[Appendix~A]{schildkraut}. Its graph appendix uses the counting normalization in \eqref{eq:cubic}; normalized-measure triple products used elsewhere in that paper must not be substituted without rescaling.

\section{The second-response nullspace}\label{sec:kernel}
After calibration, consider the vector space $\mathcal V_0$ of fully symmetric ground-zero tensors. Its elements need not be physical. Let $\K\subset\mathcal V_0$ be the kernel of the linear map in \eqref{eq:h2}. Define
\begin{equation}\label{eq:kerneldefs}
 \begin{aligned}
 D(s)&=\prod_{i=1}^{n}(s+\lambda_i),\qquad
 d_i=D'(-\lambda_i),\\
 \Xi(s,t,z)&=(s+t-z)(s+z-t)(t+z-s).
 \end{aligned}
\end{equation}

\begin{proposition}[Complete symmetric nullspace]\label{prop:kernel}
If $n\leq3$, then $\K=\{0\}$. If $n\geq4$, its elements are exactly
\begin{equation}\label{eq:kernel}
 \begin{aligned}
 E_{ijk}&=\Xi(-\lambda_i,-\lambda_j,-\lambda_k)Z_{ijk},\\
 Z_{ijk}&=\frac{\mathcal R(-\lambda_i,-\lambda_j,-\lambda_k)}
 {a_i a_j a_k d_i d_j d_k},\qquad i,j,k>0,
 \end{aligned}
\end{equation}
where $\mathcal R$ is symmetric of degree at most $n-4$ in each variable. Consequently
\begin{equation}\label{eq:nullity}
 \dim\K=\binom{n-1}{3}=\binom{N-2}{3}\quad(N\geq5).
\end{equation}
No nonresonance assumption beyond distinct rates is required.
\end{proposition}
\begin{proof}
Introduce a third independent variable and set
\[
 F(s,t,z)=\sum_{i,j,k=1}^n
 \frac{a_i a_j a_k E_{ijk}}
 {(s+\lambda_i)(t+\lambda_j)(z+\lambda_k)}.
\]
The numerator $\Pi=D(s)D(t)D(z)F$ is symmetric of coordinate degree at most $n-1$; that is, its degree in each variable separately is at most $n-1$. Vanishing second response means $\Pi(s,t,s+t)=0$. Polynomial division gives the factor $s+t-z$; symmetry supplies $s+z-t$ and $t+z-s$. These three linear polynomials are pairwise coprime, so their product divides $\Pi$. Hence $\Pi=\Xi \mathcal R$, with coordinate degree of $\mathcal R$ at most $n-4$. For $n\leq3$ this forces $\Pi=0$.

Conversely, each such product $\Xi \mathcal R$ has the required degree, and partial fractions in the three variables give \eqref{eq:kernel}. Indeed, if all tensor entries are zero, the degree-bounded interpolation polynomial $\Pi$ is zero. Since $\Pi=\Xi \mathcal R$ and the polynomial ring has no zero divisors, $\mathcal R=0$. Thus the parametrization is one-to-one even when $\Xi$ vanishes at some interpolation nodes. A monomial-symmetric basis is indexed by unordered triples of exponents from $\{0,\ldots,n-4\}$, giving $\binom{n-1}{3}$ basis elements.
\end{proof}
A nonzero element of $\K$ is an ambiguity of an unrestricted symmetric tensor, not automatically a pair of graphs. In particular, nullity alone does not establish physical nonidentifiability.

\subsection{Trace removes the five-vertex ambiguity}
Every physical tensor satisfies the counting-trace identity
\begin{equation}\label{eq:trace}
 \sum_{j=0}^n C_{ijj}=\sum_v\phi_i(v)
 =\sigma\sqrt N\,\delta_{i0}.
\end{equation}
This follows by summing $\sum_j\phi_j(v)^2=1$ at each vertex. Thus a physical difference has $\sum_{j=1}^n E_{ijj}=0$.

\begin{proof}[Proof of Theorem~\ref{thm:small}]
Calibration fixes the size, spectrum, overlaps, and ground slice. If $n\leq3$, Proposition~\ref{prop:kernel} gives $E=0$. If $n=4$, $\mathcal R$ is a constant $c$. At the smallest non-ground rate,
\[
 \Xi(-\lambda_1,-\lambda_j,-\lambda_j)
 =\lambda_1^2(\lambda_1-2\lambda_j)<0.
\]
The trace equation becomes
\[
 0=\frac{c\lambda_1^2}{a_1d_1}
 \sum_{j=1}^4\frac{\lambda_1-2\lambda_j}{a_j^2d_j^2}.
\]
The sum is strictly negative, so $c=0$. The coordinate-algebra argument in Section~\ref{sec:calibration} completes identification. The one-vertex case is included by the empty non-ground tensor.
\end{proof}

For Corollary~\ref{cor:root}, the data themselves detect root support. This supplies an additional zero contraction and reduces the polynomial degree by one; the same trace argument then applies. Appendix~\ref{app:root} gives the details. The sixth-vertex extension has the analytic proof in Appendix~\ref{app:root}; it remains outside the accepted Lean endpoints described in Section~\ref{sec:verification}.

\section{Physical tensor differences}\label{sec:physical}
A physical tensor here means the multiplication tensor of the stated vertex model; the term does not impose positivity on signed inputs or trajectories. We compare complete differences of such tensors. Change from the calibrated modal frame to the true source vertex frame. In this frame
\begin{equation}\label{eq:physical}
 C=\sum_{v=1}^N e_v^{\otimes3},\qquad
 C'=\sum_{v=1}^N q_v^{\otimes3},\qquad E=C'-C.
\end{equation}
Here $Q=\Phi(\Phi')^{\mathrm T}$ pulls the competitor's vertex frame into the source frame, and its columns $q_v$ are the pulled-back coordinate indicators. Thus
\[
 Q^{\mathrm T}Q=I,\qquad QB'Q^{\mathrm T}=B,\qquad Qb'=b.
\]
No permutation relation is assumed. The common signed ground mode gives $Q\one=\one$; consequently both multiplication tensors have the same algebra unit. If $E=0$, Section~\ref{sec:calibration} shows that $P=Q^{\mathrm T}$ is the required permutation. For a vector $h$, write $E_h=E(h,\cdot,\cdot)$, and abbreviate $E_v=E_{e_v}$. All tensor and slice norms here are Frobenius norms in an orthonormal frame. In particular, $\|E\|_{\Frob}^2=\sum_{v,w,z}E_{vwz}^2$ sums over \emph{ordered} triples; storing only distinct symmetric entries requires their multiplicities. The overlap factors $a_i a_j a_k$ belong to the measurement map, not to this norm.

\begin{lemma}[Separating slices control a physical difference]\label{lem:slices}
Let $N\geq2$. For fixed source-space vectors $h_1,\ldots,h_m$, the joint signature of vertex $v$ is $(h_1(v),\ldots,h_m(v))$. Let
\begin{equation}\label{eq:signaturegap}
 \delta_H^2=\min_{v\ne w}\sum_{r=1}^m(h_r(v)-h_r(w))^2.
\end{equation}
Then every difference \eqref{eq:physical} with a common unit satisfies
\begin{equation}\label{eq:slicebound}
 \delta_H^2\norm E_\Frob^2
 \leq(N+2)\sum_{r=1}^m\norm{E_{h_r}}_\Frob^2.
\end{equation}
\end{lemma}
\begin{proof}
Let $M'_v=C'(e_v,\cdot,\cdot)$ and $D_h=\diag(h)$. Multiplication operators for $C'$ commute. Since $M'_h=D_h+E_h$ and $[D_h,C(e_v,\cdot,\cdot)]=0$, this gives the exact identity
\begin{equation}\label{eq:commutator}
 [D_h,E_v]=-[E_h,M'_v].
\end{equation}
For any symmetric matrix $R$, diagonalizing these operators in the $Q$ frame gives
\begin{equation}\label{eq:commnorm}
 \begin{split}
 \sum_v\norm{[R,M'_v]}_\Frob^2
 &=2\bigl(\norm R_\Frob^2-
 \norm{\diag(Q^{\mathrm T}RQ)}_2^2\bigr)\\
 &\leq2\norm R_\Frob^2.
 \end{split}
\end{equation}
Indeed, the diagonal entries of $Q^{\mathrm T}M'_vQ$ are $Q_{vw}$, and $\sum_v(Q_{vw}-Q_{vz})^2=2$ for $w\ne z$. Here $\diag$ in the norm denotes the vector of diagonal entries.

Put $S_E=\sum_{v=1}^N\sum_{w\ne z}E_{vwz}^2$. Summing \eqref{eq:commutator} over $v,r$ and using \eqref{eq:commnorm} yields
\[
 \delta_H^2 S_E\leq2\sum_r\norm{E_{h_r}}_\Frob^2.
\]
Let $U_E=\sum_{v\ne w}E_{vww}^2$, and let $V_E$ be the energy of ordered triples with three distinct indices. Symmetry gives $S_E=2U_E+V_E$. The common-unit identity $E(\one,\cdot,\cdot)=0$ gives
\[
 \sum_wE_{www}^2\leq(N-1)U_E.
\]
Consequently
\[
 \norm E_\Frob^2\leq(N+2)U_E+V_E
 \leq\frac{N+2}{2}S_E,
\]
which proves the assertion.
\end{proof}
The estimate holds for a complete difference between physical tensors, however far apart; it is not a linearization of associativity at the source. The associative/orthogonal-tensor correspondence is established in Ref.~\cite{boralevi}. Here its role is the explicit common-unit estimate \eqref{eq:slicebound} and its comparison with the particular response kernel.

\section{Spectral-band contraction}\label{sec:contraction}
Return to the common orthonormal modal frame. For $N\geq3$, define
\begin{equation}\label{eq:tdefs}
 \theta=\ell/\Delta,\qquad t_i=(\lambda_i-\ell)/\Delta\in[0,1],\quad i>0,
\end{equation}
and the non-ground vectors
\begin{equation}\label{eq:vectors}
 v_p=(a_i t_i^p)_{i=1}^n,\qquad
 \kappa_p=\dist(v_p,\spanop\{v_0,v_1,v_2\}).
\end{equation}
Equivalently,
\[
 \kappa_p^2=\min_{c_0,c_1,c_2\in\R}
 \sum_{i=1}^n a_i^2(t_i^p-c_0-c_1t_i-c_2t_i^2)^2.
\]
Thus $\kappa_p$ is computable from $H_1$, with weights $a_i^2$, not equal modal weights. In contrast, the vertex gaps $\delta_b$ and $\delta_H$ are source-side quantities.

For $E\in\K$, the auxiliary tensor $Z$ defined by interpolation in \eqref{eq:kernel} annihilates $v_0,v_1,v_2$ in every slot. This definition does not divide by $\Xi$ at a possibly resonant node. To see this, use
\[
 \sum_{i=1}^n\frac{p(-\lambda_i)}{d_i}=0\qquad(\deg p\leq n-2)
\]
from Lagrange interpolation. For fixed $j,k$, the contraction is explicitly
\[
 \begin{aligned}
 \sum_i a_i t_i^r Z_{ijk}&=\frac{1}{a_j a_k d_j d_k}\\
 &\quad\cdot\sum_i\frac{t_i^r \mathcal R(-\lambda_i,-\lambda_j,-\lambda_k)}{d_i}=0
 \end{aligned}
\]
for $r=0,1,2$. Indeed, the numerator is a polynomial in $-\lambda_i$ of degree at most $(n-4)+r\leq n-2$. Symmetry gives the same cancellation in every slot. When $\K=\{0\}$ the assertions are immediate.

As a polynomial in $x$,
\begin{equation}\label{eq:xi-expansion}
 \begin{split}
 &\Xi(-\theta-x,-\theta-y,-\theta-z)\\
 &\quad=x^3+(\theta-y-z)x^2\\
 &\qquad-[\theta^2+2\theta(y+z)+(y-z)^2]x
       +c(y,z).
 \end{split}
\end{equation}
Since $b_\perp$ has modal coordinates $(0,a_1,\ldots,a_n)$ and $\Xi$ is homogeneous of degree three, the three cancelled moments leave only the cubic term and imply
\begin{equation}\label{eq:portcontraction}
 E_{b_\perp}=\Delta^3Z(v_3,\cdot,\cdot).
\end{equation}
If $u<2\ell$, every triangle gap $\lambda_i+\lambda_j-\lambda_k$ is at least $2\ell-u=\Delta(\theta-1)$. Thus
\begin{equation}\label{eq:Vnorm}
 \norm Z_\Frob\leq
 \frac{\norm E_\Frob}{\Delta^3(\theta-1)^3},\qquad
 \norm{E_{b_\perp}}_\Frob\leq
 \frac{\kappa_3}{(\theta-1)^3}\norm E_\Frob.
\end{equation}
Projection onto the span of the cancelled moments justifies replacing $v_3$ by its residual in the second inequality.

\begin{proposition}[Sharper port criterion]\label{prop:sharp}
In Theorem~\ref{thm:main}, it suffices to replace \eqref{eq:qcheb} by
\begin{equation}\label{eq:qstar}
 q_*:=\frac{\sqrt{N+2}\,\kappa_3}
 {\delta_b(\theta-1)^3}<1.
\end{equation}
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:sharp} and Theorem~\ref{thm:main}]
Equal response data give a calibrated physical difference $E\in\K$. Apply Lemma~\ref{lem:slices} with $h=b_\perp$, whose coordinate gap is $\delta_b$. Equation~\eqref{eq:Vnorm} then gives $\norm E_\Frob\leq q_*\norm E_\Frob$. A strict bound $q_*<1$ forces $E=0$ and hence the permutation conclusion.

For the explicit condition, the elementary Chebyshev identity
\begin{equation}\label{eq:cheb}
 t^3-\left(\tfrac32t^2-\tfrac9{16}t+\tfrac1{32}\right)
 =\tfrac1{32}T_3(2t-1)
\end{equation}
uses $T_3(x)=4x^3-3x$ and has absolute value at most $1/32$ on $[0,1]$. Hence
$\kappa_3\leq\norm{b_\perp}_2/32$, and $q_*\leq q_{\rm Ch}$. This proves Theorem~\ref{thm:main}.
\end{proof}
The calibrated tensor nullspace in Proposition~\ref{prop:kernel} can be large while this argument succeeds. Its elements need not satisfy the lower bound that physical differences obey.

\subsection{Joint signatures for repeated-valued ports}\label{sec:joint}
A repeated value of $b$ does not separate two vertices, but its Laplacian images may do so. The same calibrated vectors can therefore be tested through several slices, without adding ports or response orders. Let
\begin{equation}\label{eq:jointvectors}
 S=(B-\ell I)/\Delta,\qquad h_0=b_\perp,\quad
 h_1=Sb_\perp,\quad h_2=S^2b_\perp.
\end{equation}
Use their joint gap $\delta_H$ from \eqref{eq:signaturegap}, and define
\begin{equation}\label{eq:betas}
 \begin{aligned}
 \beta_0&=\kappa_3/(\theta-1)^3,\\
 \beta_1&=(\kappa_4+\theta\kappa_3)/(\theta-1)^3,\\
 \beta_2&=\frac{\kappa_5+\theta\kappa_4+
                   (\theta^2+4\theta+1)\kappa_3}{(\theta-1)^3},\\
 \beta&=(\beta_0^2+\beta_1^2+\beta_2^2)^{1/2}.
 \end{aligned}
\end{equation}

\begin{theorem}[Joint quadratic-Krylov signature]\label{thm:joint}
Let an admissible source have arbitrary finite size $N\geq3$, the signatures \eqref{eq:jointvectors}, and the residuals and constants \eqref{eq:vectors}, \eqref{eq:betas}. Suppose $\theta>1$, $\delta_H>0$, and
\begin{equation}\label{eq:qjoint}
 q_H:=\sqrt{N+2}\,\beta/\delta_H<1.
\end{equation}
Then every admissible competitor with the same known $\mu$ and the same data \eqref{eq:jets} has the same size and satisfies \eqref{eq:permutation}. Only the source is required to satisfy these extra conditions; repeated entries of $b$ are allowed.
\end{theorem}
\begin{proof}
The non-ground modal coordinates of $h_r$ are $v_r$. Multiply \eqref{eq:xi-expansion} by $x$ and $x^2$ and cancel the same three moments. For non-ground $j,k$ this gives
\begin{align}
 (E_{h_1})_{jk}/\Delta^3
 &=Z(v_4)_{jk}+(\theta-t_j-t_k)Z(v_3)_{jk},\label{eq:joint1}\\
 (E_{h_2})_{jk}/\Delta^3
 &=Z(v_5)_{jk}+(\theta-t_j-t_k)Z(v_4)_{jk}\notag\\
 &\quad-[\theta^2+2\theta(t_j+t_k)
                  +(t_j-t_k)^2]Z(v_3)_{jk}.\label{eq:joint2}
\end{align}
Here $Z(v_p)$ means its contraction in the first slot. The coefficient magnitudes are bounded by $\theta$ and $\theta^2+4\theta+1$, respectively, because $\theta>1$ and $t_j,t_k\in[0,1]$. Projection and \eqref{eq:Vnorm} yield
$\norm{E_{h_r}}_\Frob\leq\beta_r\norm E_\Frob$.
Lemma~\ref{lem:slices} now gives $\norm E_\Frob\leq q_H\norm E_\Frob$. Since $q_H<1$, $E=0$; the common multiplication table then yields the simultaneous vertex permutation by the argument of Section~\ref{sec:calibration}.
\end{proof}
For a fixed $L,b$, the quantities $\Delta,t_i,h_r,\kappa_p$, and $\delta_H$ do not change with $\mu$, since $B-\ell I=L-\nu_1I$ with $\nu_1$ the smallest positive Laplacian eigenvalue. Meanwhile the three $\beta_r$ tend to zero as $\mu\to\infty$. The joint gap is positive exactly when the tuple $(b,Lb,L^2b)$ separates vertices: the change of signatures is invertible triangular rescaling plus constant shifts. Thus every fixed cyclic source with this tuple separation enters the joint regime for sufficiently large known decay.

Root support does not by itself imply this condition. On a long path rooted at an endpoint, several remote vertices have the same zero values in $b,Lb,L^2b$. Failure of the criterion is not a nonidentifiability result. Appendix~\ref{app:families} supplies a rooted dense family for which it succeeds. For its thirteen-vertex source, the root port $b=e_0$ in vertex coordinates has $\delta_b=0$, while $\delta_H^2=61/1054152$ and $q_H<0.04215$ at $\mu=4$ (Table~\ref{tab:rootwitnesses}). Thus the joint criterion applies where the separated-port criterion does not, beyond both universal small-source size ranges.

\section{Stability with exact calibration}\label{sec:stability}
We now change the data regime: the transfer values may differ, but calibration is fixed exactly. For $N\geq3$, assume that the two physical tensors have \emph{exactly common} $H_1$ calibration and the same signed ground slice. Their $H_2$ values need not coincide. Choose any $2N-1$ distinct positive values on each of the $s$ and $t$ axes; the two axes may use the same nodes. Let $\M:\mathcal V_0\to\R^{(2N-1)^2}$ return the corresponding second-transfer differences in \eqref{eq:h2}. Its domain has the unweighted Frobenius norm just specified, and its output has the Euclidean norm. These are samples of the ideal transfer function, obtained from exact response data by the continuation argument of Section~\ref{sec:calibration}; they are not finite-horizon time samples.

\begin{lemma}[A sufficient exact grid]\label{lem:grid}
The grid operator has $\ker\M=\K$.
\end{lemma}
\begin{proof}
Put $D_N(s)=\prod_{i=0}^n(s+\lambda_i)$. Multiplying a second-transfer difference by
$D_N(s)D_N(t)D_N(s+t)$ gives a polynomial of degree at most $2N-2$ in each variable: each summand is a product of degree-$(N-1)$ factors evaluated at $s$, $t$, and $s+t$. For each sampled $t$, the $2N-1$ distinct $s$ nodes force the polynomial in $s$ to vanish. Each of its coefficients then vanishes at all $2N-1$ nodes in $t$, so it vanishes identically. Positivity of the nodes and rates keeps every denominator nonzero. The converse is immediate. The same degree argument applies to full tensor differences before the ground slice is removed, since $D_N$ includes every rate. This observation will be used in Corollary~\ref{cor:finite}.
\end{proof}
The orthogonal complement $\K^\perp$ is taken \emph{inside} $\mathcal V_0$. Define the least measurement gain by
\[
 \sigma_\M=\min_{\substack{R\in\K^\perp\\\|R\|_{\Frob}=1}}\|\M R\|_2.
\]
This minimum exists and is positive. Indeed, the restriction to $\K^\perp$ is injective by Lemma~\ref{lem:grid}, and its unit sphere is compact. The sphere is nonempty in the present $N\geq3$ regime: the ground-zero modal tensor $e_1^{\otimes3}$ has the strictly positive sample
\[
 \frac{a_1^3}{(s+\lambda_1)(t+\lambda_1)(s+t+\lambda_1)},
\]
so $\M$ is nonzero and $\K^\perp\ne\{0\}$. Thus $\sigma_\M$ is the attained least gain, rather than an additional injectivity assumption.

Suppose fixed source signatures $h_1,\ldots,h_m$ satisfy, for some $\beta\geq0$,
\begin{equation}\label{eq:bundle}
 \left(\sum_r\norm{(E_K)_{h_r}}_\Frob^2\right)^{1/2}
 \leq\beta\norm{E_K}_\Frob\quad(E_K\in\K),
\end{equation}
with $\delta_H>0$ and $q=\sqrt{N+2}\beta/\delta_H<1$. The separated-port case uses one signature and $\beta=\kappa_3/(\theta-1)^3$; the joint case uses \eqref{eq:betas}. Set $B_H=(\sum_r\norm{h_r}_2^2)^{1/2}$.

\begin{theorem}[Fixed-calibration tensor stability]\label{thm:stability}
Under the exact common calibration above, assume the source signatures have $\delta_H>0$ and satisfy \eqref{eq:bundle} with $\beta\geq0$ and $q=\sqrt{N+2}\beta/\delta_H<1$. Then every physical competitor with that calibration satisfies
\begin{equation}\label{eq:stability}
 \norm{C'-C}_\Frob\leq
 \frac{\sqrt{N+2}\,B_H}{\delta_H(1-q)\sigma_\M}
 \norm{\M(C'-C)}_2.
\end{equation}
\end{theorem}
\begin{proof}
Orthogonally decompose $E=C'-C=E_K+R$, with $E_K\in\K$ and $R\in\K^\perp$. Then
\[
 \norm R_\Frob\leq\norm{\M E}_2/\sigma_\M,
 \quad
 \left(\sum_r\norm{R_{h_r}}_\Frob^2\right)^{1/2}
 \leq B_H\norm R_\Frob.
\]
Lemma~\ref{lem:slices} applies to the full physical difference $E$, although its two orthogonal components need not be physical. Combining it with \eqref{eq:bundle} gives
\[
 \norm E_\Frob\leq q\norm E_\Frob+
 \frac{\sqrt{N+2}B_H}{\delta_H}\norm R_\Frob.
\]
Here $\norm{E_K}_\Frob\leq\norm E_\Frob$ by orthogonality. Rearranging proves \eqref{eq:stability}.
\end{proof}
The constant in \eqref{eq:stability} separates three losses: poor vertex separation ($\delta_H$), proximity to the contraction threshold ($1-q$), and poor conditioning of the sampled response operator ($\sigma_\M$). This is a global tensor-completion estimate with fixed calibration, not an end-to-end bound for graph recovery from noisy observations. Errors in estimated rates, overlaps, damping, the signed unit, finite-amplitude derivatives, and finite-horizon continuation require additional analysis. Passing from tensor error to an edge-error bound or to a certified reconstruction algorithm is also a separate step. General orthogonal-tensor perturbation results, such as those of Auddy and Yuan~\cite[arXiv v2, Theorem~2.4]{auddy}, address errors once a full tensor is available; they do not by themselves invert this projected measurement operator.

The least singular value $\sigma_\M$ may be very small. Increasing known damping improves the uniqueness contraction but can attenuate the response and worsen measurement conditioning. There is no conflict with the absence of a class-uniform inverse modulus under bare cyclicity, demonstrated in Appendix~\ref{app:instability}.

\begin{corollary}[Finite ideal transfer values with a size cap]\label{cor:finite}
Suppose source and competitor are known to have at most $M$ vertices. Equality of $H_1$ at $2M$ distinct positive points and of $H_2$ on a positive $(2M-1)\times(2M-1)$ grid forces full equality of $H_1,H_2$. Hence it identifies any source covered by Theorem~\ref{thm:small}, Corollary~\ref{cor:root}, Theorem~\ref{thm:main}, or Theorem~\ref{thm:joint} among admissible competitors satisfying that cap.
\end{corollary}
\begin{proof}
The numerator of the rational difference of the two $H_1$ functions has degree at most $2M-1$, so the first samples give common calibration. The interpolation argument of Lemma~\ref{lem:grid}, with the conservative size bound $M$, applies to the full tensor difference before its ground slice is known to vanish: the denominator $D_N$ already includes the ground rate. It gives equality of $H_2$, after which \eqref{eq:sign} gives signed calibration.
\end{proof}
The counts concern exact transformed values, not a number of finite-amplitude scalar recordings. Without a size cap, finitely many $H_1$ values are not asserted to exclude arbitrarily larger competitors.

\section{Examples and scope boundaries}\label{sec:examples}
The examples have distinct roles. The four-vertex pair isolates information gained at second order; its calibrated unrestricted tensor kernel is already zero. The thirteen-vertex example instead tests the large-nullspace mechanism. Weighted \mbox{paths} give an unbounded sparse family, and Appendix~\ref{app:families} gives repeated-valued rooted profiles covered by joint signatures.
\begin{figure*}[t]
\centering
\includegraphics[width=0.44\textwidth]{figures/graph_A.pdf}\hspace{0.04\textwidth}
\includegraphics[width=0.44\textwidth]{figures/graph_Aprime.pdf}
\caption{A four-vertex pair indistinguishable by linear response. Labels give positive edge weights; edge crossings are not vertices. The orange vertex is the common port $b=e_1$. The two generators are orthogonally conjugate by a transformation fixing both the port and the constant vector, but are not related by a vertex permutation. Their first responses coincide. The second-response distinction is shown in Figure~\ref{fig:responses}.}
\label{fig:graphpair}
\end{figure*}
\subsection{A linearly indistinguishable graph pair}
Linear-data ambiguity also occurs in interior spectral graph problems~\cite[Figure~1 and Appendix~A]{blastenheat}. The following pair has a single cyclic port and an exact second-response distinction. For $\mu=1$ and $b=e_1$, consider the four-vertex generator
\begin{equation}\label{eq:exampleA}
 A=-B=\begin{pmatrix}
 -4&3/2&1&1/2\\
 3/2&-4&1/2&1\\
 1&1/2&-4&3/2\\
 1/2&1&3/2&-4
 \end{pmatrix}.
\end{equation}
Let $v=(0,1,2,-3)^{\mathrm T}$ and $U=I-vv^{\mathrm T}/7$. Then $U$ is orthogonal and fixes $\one$ and $b$. The conjugate $A'=UAU^{\mathrm T}$ also has positive off-diagonal entries and row sum $-1$. Its diagonal is $(-4,-190/49,-172/49,-226/49)$, so it is not a permutation of $A$.

Both sources are cyclic, with full rates $1,4,5,6$ and $a_i^2=1/4$. They have the same
\[
 H_1(s)=\tfrac14\left(\frac1{s+1}+\frac1{s+4}
                         +\frac1{s+5}+\frac1{s+6}\right),
\]
but direct rational evaluation gives
\begin{equation}\label{eq:examplegap}
 H_{2,A}(2,3)-H_{2,A'}(2,3)
 =\frac{22103}{38336094720}>0.
\end{equation}
Appendix~\ref{app:pair} records the full pair. It is a physical ambiguity of linear response, not a counterexample to second-response identification. The small difference also cautions against treating exact uniqueness as an experimental signal-to-noise guarantee.
\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{figures/response_pair.pdf}

\caption{Responses of the exact pair in Figure~\ref{fig:graphpair}. Top: the identical first-response functions. Bottom: $10^6\Delta H_2(s)$, where $\Delta H_2(s)=H_{2,A}(s,3)-H_{2,A^\prime}(s,3)$. The marked value at $s=2$ is the exact rational value in \eqref{eq:examplegap}. Curves evaluate the stated resolvent formulas; they are not noisy measurements or a reconstruction experiment.}
\label{fig:responses}
\end{figure}

\subsection{An identifiable source with a large tensor nullspace}
A rational thirteen-vertex example has $\mu=1$, non-ground rates $1000,\ldots,1011$, and normalized port
\[
 b_0=-5/21,\qquad b_j=4j/105\quad(1\leq j\leq12).
\]
The Helmert construction in Appendix~\ref{app:families} gives a connected positive-edge graph with these data. It has
\begin{equation}\label{eq:13}
 \dim\K=165,\qquad
 q_{\rm Ch}^2=\frac{404952271185}{49828871300939990192128}<1.
\end{equation}
Thus Theorem~\ref{thm:main} proves global physical identification despite 165 unrestricted symmetric null directions. This example requires neither a claim that arbitrary thirteen-vertex sources are identifiable nor a numerical rank extrapolation.

\subsection{Sparse sources of unbounded size}
For each $N\geq2$, take a path with edge $(j,j+1)$ of weight $j$, and set
\[
 b=\frac{(1,2,\ldots,N)^{\mathrm T}}{\norm{(1,2,\ldots,N)}_2},
 \qquad \mu=4N(N+1).
\]
This port is cyclic and has distinct entries. With $D=4N$, the sufficient contraction satisfies
\begin{equation}\label{eq:pathq}
 q_{\rm Ch}^2\leq
 \frac{(N+2)N(N^2-1)}{12\cdot1024\,N^6}<1
 \qquad(N\geq3).
\end{equation}
The two-vertex case follows from Theorem~\ref{thm:small}. The proof in Appendix~\ref{app:families} establishes an unbounded sparse family, rather than only checking finitely many sizes. The decay is deliberately size dependent; \eqref{eq:pathq} is not a fixed-decay theorem for every weighted path.

\section{Discussion}\label{sec:discussion}
The central distinction is between an arbitrary symmetric cubic tensor and the multiplication tensor of an actual graph model. Ordinary second response leaves the explicit kernel in Proposition~\ref{prop:kernel}. Physical trace removes its first nontrivial small-size case. In arbitrary dimension, a common unit and separating signatures provide a lower bound on physical differences, while spectral-band moment cancellation provides the competing upper bound. Neither inequality alone is an inverse theorem.

The assumptions delimit the stated result, but their roles differ. Counting geometry, collocation, and the coordinatewise reaction produce the symmetric multiplication algebra. Cyclicity makes every mode visible and forces a simple spectrum; Appendix~\ref{app:instability} shows what can fail without visibility. Normalization fixes the root-detection bound, and positive uniform decay is retained throughout. We do not claim that every assumption is necessary for every conclusion. The single-vector criterion excludes repeated profile entries; the joint criterion replaces this with separation by $(b,Lb,L^2b)$, not with an assertion that every rooted graph is covered. An unrestricted all-size theorem at arbitrary fixed decay remains unresolved here, as does universal six-vertex identification for distributed cyclic ports outside the established sufficient regimes.

The finite grid isolates a mathematically controlled completion step. A practical inverse would still need reliable temporal-kernel estimation, order and spectral calibration, and uncertainty propagation through physical reconstruction. Larger damping can help exact separation while suppressing the measured signal. Consequently the conditional estimate should guide, rather than stand in for, a noise-aware experimental analysis.

Further questions include extending the identification regimes, exploiting higher response orders, and propagating measurement error through spectral calibration and graph reconstruction.

\section{Verification and contributions}\label{sec:verification}
The supplied Lean 4/mathlib evidence~\cite{lean4,mathlib} retains the original 49-module evidence and adds eight accepted paper-facing interface modules, giving 57 modules. A separately scoped Phaedrus six-vertex-source extension contributes fourteen further mathematical modules after deduplication, giving 71 unique mathematical modules in the compatibility-checked union (plus one generated audit driver). These counts measure implementation size, not manuscript coverage. Its original-graph endpoints cover the separated-port criterion (Theorem~\ref{thm:main}), small-source identification (Theorem~\ref{thm:small}), and the literal joint quadratic-Krylov criterion (Theorem~\ref{thm:joint}). In the last case, the formal chain includes the stated weighted projection residuals and signature formulas, permits repeated port entries, and reaches ordinary response jets and one simultaneous permutation of the original Laplacian, generator, and signed port. Only the source is required to satisfy the additional identification criterion; competitor size and topology are initially unrestricted within the admissible cyclic class.

The positive-grid kernel equivalence (Lemma~\ref{lem:grid}) and the general fixed-calibration physical-tensor estimate (Theorem~\ref{thm:stability}) are also accepted. The latter derives a genuine attained positive least measurement gain on the nontrivial complement. Exact spectral/overlap and signed-unit calibration, the separating source signatures, and the explicit kernel-bundle bound remain hypotheses. Only the full difference $C'-C$ must be physical; its orthogonal components need not be. Applying the general estimate to the particular joint $\beta$ in \eqref{eq:betas} is an analytic specialization here, not a separately packaged formal endpoint.

The 57-module interfaces now construct local actual response maps, prove their measured-jet independence from the selected representative, and connect the measured jets to the original-graph conclusions of Theorems~\ref{thm:main} and~\ref{thm:joint} (A and C in the Lean names). They also prove invariance of the literal residual and signature criterion for Theorem~\ref{thm:joint} under reindexing and oriented eigenbasis choice. A single stability interface supplies the attained least gain and estimate while retaining the kernel-bundle and exact-calibration hypotheses. A connected three-vertex path with a normalized separated port supplies a fully formal positive application; pole-grid, tensor-norm and noncyclic-port checks record domain boundaries. Further results retain their analytic proofs without being promoted to accepted endpoints: the separate nullity-dimension count, the sharper-$q_*$ graph conclusion, the rooted-six extension, the finite-data size-cap corollary, and the separately stated high-decay and example-family results. In particular, the accepted components used in a proof do not by themselves establish a separately packaged endpoint for every consequence. The companion claim map states this distinction result by result.

The separate six-vertex extension proves identification of one literal positive connected source against arbitrary-size admissible cyclic competitors, with known decay one and exact response jets. It does not prove the universal rooted-six Corollary~\ref{cor:root}, and is not substituted for that corollary. The companion maps six of the eleven named result blocks to qualified formal endpoints; the other blocks retain partial components or analytic consequences. This is a named-result inventory, not a percentage of all manuscript claims.

The original 49-module build and its 403 standard-only audit outputs are preserved. The later 57-module acceptance reports a zero-case-reuse cold build and 453 standard-only outputs. The deduplicated union compiled 71 mathematical modules and one audit driver, with 538 distinct public and 24 private declarations checked using only standard axioms. That union run resumed after its first module; no pre-existing external case objects were used. An initial audit-driver naming failure was corrected without mathematical-source changes and remains in the record. The independent union review checked source/log integrity and named-result mappings, not every proof body anew. This manuscript update inspected those records without rerunning Lean; it is not a new Ultra Pass A/B round or a new formal acceptance. The companion records toolchain pins and replay limitations; dependency workspaces remain external. Separate rational checks reproduce the finite examples and identities.

Mark Gladden directed the AbPh research and publication preparation through EQP AI and is the author responsible for the manuscript. OpenAI models contributed to mathematical development, derivations, proof drafts, code, literature comparison, criticism, scoped Lean work, and writing. The mathematical and editorial assessments include AI scientific review; they do not constitute external human peer review.

\clearpage
\nobalance
\onecolumn
\section*{Acknowledgments and availability}
The author acknowledges the cited mathematical foundations and the Lean and mathlib communities. EQP AI supported the research. The companion supplies editable \LaTeX, figure code, exact checks, formal evidence, and an index of comparison texts and original URLs. Its current claim and scope notes reconcile the earlier disclosures with the 57-module interfaces and separately scoped 71-module union while preserving frozen historical records. No public archive is claimed.

\appendix
\renewcommand{\theequation}{\Alph{section}\arabic{equation}}
\renewcommand{\theHequation}{\Alph{section}.\arabic{equation}}
\setcounter{equation}{0}
\section{Root support and the six-vertex corollary}\label{app:root}
Let $\mathcal B(t)=K_2(t,t)$. From \eqref{eq:k2},
\begin{equation}\label{eq:rootdetect}
 \mathcal B'(0)=\sum_{v\in V}b_v^3,\qquad
 \left|\sum_v b_v^3\right|
 \leq\sum_v|b_v|^3\leq\max_v|b_v|\sum_v b_v^2\leq1.
\end{equation}
The equality $|\mathcal B'(0)|=1$ holds exactly when $b=\sigma e_r$, with the sign determined by $\mathcal B'(0)=\sigma$. Exact kernel continuation supplies this derivative as a limit; it is not an extra initial-state experiment. Thus a rooted source can only have a rooted competitor with the same sign under equality of $H_1,H_2$.

For such a source, multiplication by $b$ is the operator $\sigma b b^{\mathrm T}$. In the common modal frame, both physical tensors therefore have the same contraction with $a$, so $\sum_k a_kE_{ijk}=0$. If $\widetilde E_{ijk}=a_i a_j a_kE_{ijk}$, then $\sum_k\widetilde E_{ijk}=0$. In the proof of Proposition~\ref{prop:kernel}, this removes the leading coefficient of the numerator in each variable: $\Pi$ has coordinate degree at most $n-2$, rather than $n-1$.

For $n\leq4$ the three-plane divisibility then makes $\Pi=0$. For $n=5$, $\Pi=c\Xi$. The physical trace at the smallest non-ground rate is again a nonzero factor times
$\sum_j(\lambda_1-2\lambda_j)/(a_j^2d_j^2)$, which is strictly negative. Therefore $c=0$. This proves Corollary~\ref{cor:root}, without assuming root support for the competitor and without a spectral-band condition.

\section{Explicit physical examples and unbounded families}\label{app:families}
\setcounter{equation}{0}
\subsection{The four-vertex pair}\label{app:pair}
For \eqref{eq:exampleA}, the conjugate generator is
\begin{equation}\label{eq:Aprime}
 A'=\begin{pmatrix}
 -4&17/14&3/7&19/14\\
 17/14&-190/49&73/98&45/49\\
 3/7&73/98&-172/49&131/98\\
 19/14&45/49&131/98&-226/49
 \end{pmatrix}.
\end{equation}
Both matrices have row sum $-1$ and strictly positive off-diagonal entries. The determinant of $[b,Ab,A^2b,A^3b]$ for $A$ is $-15/2$, so the port is cyclic; orthogonal conjugacy fixing $b$ preserves that property. Equality of $H_1$ follows directly from the same conjugacy. For arbitrary matrices in this model,
\begin{equation}\label{eq:vertexH2}
 H_2(s,t)=b^{\mathrm T}(B+(s+t)I)^{-1}
 \bigl((B+sI)^{-1}b\odot(B+tI)^{-1}b\bigr).
\end{equation}
Evaluating this expression in rational arithmetic gives \eqref{eq:examplegap}. No eigenvector rounding enters this check.

\subsection{A rational dense family}
Index vertices by $0,\ldots,N-1$. Let $H$ be the integer Helmert matrix: its first column is $\one$; column $k\geq1$ has $k$ leading ones, then $-k$, then zeros. Thus $H^{\mathrm T}H=\diag(g_i)$, where $g_0=N$ and $g_k=k(k+1)$. Put
\begin{equation}\label{eq:dense}
 \begin{gathered}
 \lambda=(1,1000,1001,\ldots,998+N),\qquad
 L=H\diag\left(\frac{\lambda_i-1}{g_i}\right)H^{\mathrm T},\\
 S_N=\sum_{j=1}^{N-1}j^2,\qquad
 b_0=\frac{400-S_N}{400+S_N},\qquad
 b_j=\frac{40j}{400+S_N}\quad(1\leq j<N).
 \end{gathered}
\end{equation}
The port norm is exactly one. At the sizes displayed in Table~\ref{tab:witnesses}, the supplied rational certificates check positive off-diagonal graph weights, nonzero overlaps, distinct port entries, and the stated inequality. This finite table is not an assertion that every size in this particular dense formula has all the required properties. The unbounded sparse and rooted families below have separate analytic proofs.

\begin{table}[ht]
\centering
\caption{Exact-certificate examples in \eqref{eq:dense}. Nullity refers to the symmetric ground-zero tensor space after calibration, not to a family of indistinguishable graphs. Decimal values summarize rational inequalities $q_{\rm Ch}^2<1$.}\label{tab:witnesses}
\begin{tabular}{@{}rrr@{}}
\toprule
$N$ & Calibrated tensor nullity $\binom{N-2}{3}$ & $q_{\rm Ch}$ (approximately)\\
\midrule
12 & 120 & $1.6104\times10^{-6}$\\
13 & 165 & $2.8508\times10^{-6}$\\
20 & 816 & $5.8449\times10^{-5}$\\
50 & 17296 & $2.9466\times10^{-2}$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The weighted-path family}
Let $r=(1,\ldots,N)^{\mathrm T}$ and give edge $(j,j+1)$ weight $j$. Directly,
\begin{equation}\label{eq:pathproof}
 Lr=-\one+Ne_N,\qquad \norm L_2\leq4N.
\end{equation}
An irreducible symmetric tridiagonal matrix has simple eigenvalues and no eigenvector can vanish at an endpoint: the eigenvector recurrence would propagate zero through every coordinate. If $L\phi=\nu\phi$ with $\nu>0$, then $\ip\phi\one=0$ and
$\nu\ip\phi r=N\phi_N\ne0$. The ground overlap is positive as well, proving cyclicity of $b=r/\norm r_2$.

Here $\delta_b=1/\norm r_2$ and
\begin{equation}\label{eq:pathvariance}
 \frac{\norm{b_\perp}_2^2}{\delta_b^2}
 =\sum_{j=1}^N\left(j-\frac{N+1}{2}\right)^2
 =\frac{N(N^2-1)}{12}.
\end{equation}
With $D=4N$ and $\mu=4N(N+1)$, $D/(\mu-D)=1/N$. Substitution into Corollary~\ref{cor:decay} gives \eqref{eq:pathq}. This proves the claim for every $N\geq3$; the small-source theorem covers $N=2$.

\subsection{A rooted family with a separating joint signature}
Use the same Helmert frame and put, for $1\leq k<N$,
\begin{equation}\label{eq:rootfamily}
 \nu_k=1+\frac{N-1-k}{4N^2},\qquad
 L=H\diag\left(0,\frac{\nu_1}{g_1},\ldots,\frac{\nu_{N-1}}{g_{N-1}}\right)H^{\mathrm T},
 \qquad b=e_0.
\end{equation}
Here $e_0$ is the indicator of vertex zero in the vertex basis, not the modal ground vector. These positive Laplacian rates are distinct and decreasing in the displayed frame; they may be reordered to use \eqref{eq:rates}. All overlaps with $e_0$ are nonzero. For $0\leq i<j<N$, the graph weights and their consecutive root-edge differences satisfy
\begin{equation}\label{eq:rootweights}
 \begin{gathered}
 w_{ij}=\frac{\nu_j}{j+1}-\sum_{k=j+1}^{N-1}\frac{\nu_k}{k(k+1)}>0,\\
 w_{0j}-w_{0,j+1}=\frac{\nu_j-\nu_{j+1}}{j+1}>0
 \qquad(1\leq j<N-1).
 \end{gathered}
\end{equation}
The first inequality follows by replacing each tail rate by the larger $\nu_j$ and telescoping. The root is separated by $b$; the remaining vertices are separated by their entries in $Lb$, because their root-edge weights are distinct. Thus $(b,Lb,L^2b)$ separates all vertices. Theorem~\ref{thm:joint} applies for sufficiently large known $\mu$ at every fixed $N\geq3$. The certificates also check $\mu=4$ at $N=6,13,20$; no claim that $\mu=4$ works for every $N$ is made.

For rational checks without square-root decisions, apply $(x+y)^2\leq2(x^2+y^2)$ to $\beta_1$ and $(x+y+z)^2\leq3(x^2+y^2+z^2)$ to $\beta_2$ in \eqref{eq:betas}, retaining $\beta_0^2$ exactly. This gives
\begin{equation}\label{eq:betahat}
 \beta^2\leq\widehat\beta^2:=
 \frac{[1+2\theta^2+3(\theta^2+4\theta+1)^2]\kappa_3^2
 +(2+3\theta^2)\kappa_4^2+3\kappa_5^2}{(\theta-1)^6}.
\end{equation}
The supplied examples verify $(N+2)\widehat\beta^2<\delta_H^2$ exactly. This is a conservative sufficient check, not a claim that \eqref{eq:betahat} is sharp.

\begin{table}[ht]
\centering
\caption{Repeated-port witnesses from \eqref{eq:rootfamily}, with $b=e_0$ and $\mu=4$. All have $\delta_b=0$. The last column is a strict decimal upper bound for $\sqrt{(N+2)\widehat\beta^2/\delta_H^2}$, hence a conservative upper bound for $q_H$, not its computed exact value. Each bound is certified by squaring the displayed decimal and comparing rational numbers.}\label{tab:rootwitnesses}
\begin{tabular}{@{}rrr@{}}
\toprule
$N$ & Exact $\delta_H^2$ & Conservative upper bound for $q_H$\\
\midrule
6 & $17/6400$ & $0.00965199$\\
13 & $61/1054152$ & $0.04214871$\\
20 & $325/37896336$ & $0.07742692$\\
\bottomrule
\end{tabular}
\end{table}

The $N=13$ and $N=20$ rows of Table~\ref{tab:rootwitnesses} therefore use Theorem~\ref{thm:joint}, not the small-source or rooted-six results. The exact rational residual squares and conservative $q_H^2$ certificates are retained in the companion and independently checked by the supplied rational-arithmetic script. These are finite analytic examples, not additional accepted Lean family theorems or noisy reconstructions.

\section{Visibility and conditioning controls}\label{app:instability}

\setcounter{equation}{0}
\subsection{Cyclicity does not give a class-uniform inverse modulus}
Let $L_\omega=\omega\left(\begin{smallmatrix}1&-1\\-1&1\end{smallmatrix}\right)$, with $\omega=1$ or $2$, and fix $\mu>0$. Write
\begin{equation}\label{eq:nearcyclic}
 \phi_0=(1,1)^{\mathrm T}/\sqrt2,\quad
 \phi_1=(1,-1)^{\mathrm T}/\sqrt2,\quad
 b_\varepsilon=\sqrt{1-\varepsilon^2}\,\phi_0+\varepsilon\phi_1,
 \quad0<\varepsilon<1.
\end{equation}
Each port is normalized and cyclic. The two Laplacians remain operator distance $2$ apart, even after a vertex permutation. In coordinates $x\phi_0+z\phi_1$, the dynamics and output are
\begin{equation}\label{eq:nearcyclicODE}
 \begin{aligned}
 \dot x&=-\mu x+(x^2+z^2)/\sqrt2+\sqrt{1-\varepsilon^2}\,f,\\
 \dot z&=-(\mu+2\omega)z+\sqrt2xz+\varepsilon f,\\
 y&=\sqrt{1-\varepsilon^2}\,x+\varepsilon z.
 \end{aligned}
\end{equation}
On a fixed horizon and a sufficiently small common ball in the supremum norm of $C([0,\tau])$, variation of constants gives $z=O(\varepsilon)$ uniformly, with constants independent of small $\varepsilon$ and of $\omega\in\{1,2\}$. The effect of $z^2$ on $x$ is $O(\varepsilon^2)$, and the direct contribution $\varepsilon z$ to the output has the same order. A Gronwall estimate therefore bounds the difference of the two response maps by $O(\varepsilon^2)$, while their graph distance is fixed. Applying the same estimates to the first and mixed-second variational equations gives convergence of their operator norms, with supremum-norm temporal inputs and output. Thus neither the response-map supremum norm on that input ball nor the first-two-derivative operator norms admit an inverse modulus tending to zero uniformly over the normalized cyclic class. This does not negate identification of any fixed source or a source-dependent conditional estimate.

\subsection{A noncyclic port can miss internal graph structure at every order}
Join a root by weight-one edges to six hidden vertices. On the hidden vertices choose either a six-cycle or two disjoint triangles, with all those edges of weight one. Both full graphs are connected and nonisomorphic. Set $\mu=1$ and $b=e_{\rm root}$. Starting from zero, all hidden states stay equal, and both systems reduce exactly to
\begin{equation}\label{eq:hidden}
 \dot r=-7r+6z+r^2+f,\qquad
 \dot z=r-2z+z^2,\qquad y=r.
\end{equation}
Their scalar response germs agree to every order. The port explores a two-dimensional invariant subspace and is not cyclic. Thus this example explains the visibility assumption; it is not a counterexample within the admissible cyclic class.

\section{Local response maps and their analytic boundary}\label{app:localresponse}
\setcounter{equation}{0}
This appendix makes explicit the standard local argument underlying the response maps used in Section~\ref{sec:model}. The original formal endpoints retain actual-response existence and local $C^2$ regularity as premises; the later paper-facing interfaces additionally construct such responses and supply compact applications of Theorems~\ref{thm:main} and~\ref{thm:joint}, as described in Section~\ref{sec:verification}.

Use the supremum norm on $X=C([0,\tau];\R^N)$, with the Euclidean norm on the vertex coordinates. The symmetric matrix $B=\mu I+L$ is positive definite, so $\|e^{-Bt}\|_{2\to2}\leq1$ for $t\geq0$. The zero-state integral equation is the fixed-point equation $x=\mathcal T_f(x)$, where
\begin{equation}\label{eq:localfixedpoint}
 (\mathcal T_f(x))(t)=\int_0^t e^{-B(t-s)}\bigl(x(s)\odot x(s)+bf(s)\bigr)\,ds.
\end{equation}
Choose $R>0$ with $\tau R\leq1/4$ and $\|f\|_\infty\leq R/(2\tau\|b\|_2)$. On the closed radius-$R$ ball in $X$,
\[
 \|\mathcal T_f(x)\|_X\leq\tau R^2+\tau\|b\|_2\|f\|_\infty\leq3R/4,
 \qquad
 \|\mathcal T_f(x)-\mathcal T_f(\widetilde x)\|_X\leq2\tau R\|x-\widetilde x\|_X.
\]
The contraction theorem gives a unique small solution throughout the fixed horizon. The continuous integrand makes it a classical $C^1$ solution in time, with zero initial state. The map $(x,f)\mapsto x-\mathcal T_f(x)$ is smooth between these Banach spaces, and its $x$ derivative at $(0,0)$ is the identity. The implicit-function theorem gives smooth local dependence on $f$; terminal evaluation and the linear functional $b^{\mathrm T}$ preserve it. Differentiating this integral equation gives precisely the two variational equations \eqref{eq:variations}, with $z_{fg}=\tfrac12D^2x(0)[f,g]$. Thus the ordinary mixed derivative has the normalization used throughout. The argument is local in input amplitude and makes no assertion about global solutions for arbitrary forcing.

\input{references.tex}

\end{document}

%% file: figures/proof_route.tex
\begin{tikzpicture}[font=\small,box/.style={draw=blue!45!black,rounded corners=2pt,align=center,inner sep=7pt},>=Latex]
\node[box,text width=6.25in] (top) at (0,0) {Equal first and mixed-second response on one fixed horizon\\Common $N,\lambda_i,a_i,\sigma$; tensor difference $E=C'-C$};
\node[box,text width=2.85in] (response) at (-1.68in,-1.03in) {\textbf{Response constraint} (modal frame)\\[4pt]$E\in\K$: three cancelled moments\\[5pt]$\displaystyle\mathcal S_H(E)\leq\beta\|E\|_{\Frob}$\\[3pt]Spectral-band estimate, Section~\ref{sec:contraction}};
\node[box,draw=orange!65!black,text width=2.85in] (physical) at (1.68in,-1.03in) {\textbf{Physical constraint} (vertex frame)\\[4pt]$C'=\sum_vq_v^{\otimes3}$, $Q^{\mathrm T}Q=I$, $Q\one=\one$\\[5pt]$\displaystyle\|E\|_{\Frob}\leq\frac{\sqrt{N+2}}{\delta_H}\mathcal S_H(E)$\\[3pt]Separating-slice estimate, Lemma~\ref{lem:slices}};
\node[box,text width=6.25in] (bottom) at (0,-2.12in) {$q=\sqrt{N+2}\,\beta/\delta_H<1\quad\Longrightarrow\quad E=0$\\[3pt]The common multiplication table fixes vertices up to one permutation};
\draw[->] (top.south) -- ++(0,-.14in) -| (response.north);
\draw[->] (top.south) -- ++(0,-.14in) -| (physical.north);
\draw[->] (response.south) -- ++(0,-.13in) -| (bottom.north);
\draw[->] (physical.south) -- ++(0,-.13in) -| (bottom.north);
\end{tikzpicture}